\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb{F}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\Y}{\mathcal{Y}}
\renewcommand{\H}{\mathcal{H}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\QD}{\mathsf{D}_{\Q}}
\newcommand{\ind}{\mathbf{1}}

\title{PAC Learning with Query Feedback:\\ Quadratic Dependence on the Query Dimension\\ Is Necessary in General}
\hypersetup{pdftitle={PAC Learning with Query Feedback: Quadratic Dependence on the Query Dimension Is Necessary in General},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In realizable multiclass PAC learning with query feedback, each training example gives one binary answer: whether its true label lies in a subset of the label space chosen by the learner from a fixed query family $\Q$. The query dimension $D$ of a hypothesis class is known to bound the sample complexity from below by order $D/\eps$ and from above by order $D^2/\eps$, up to factors polylogarithmic in the number $K$ of labels and the inverse failure probability (previous best bounds). We show that the quadratic upper bound cannot be improved in general by more than such factors. For infinitely many values of $D$ we construct a finite class and a query family whose sample complexity is at least $D^2/(128\,\eps\log_2^2K)$ for every $\eps\le 1/8$ and every failure probability at most $1/2$. The labels at $d$ instances share a hidden vector over a finite field. One complete label reveals this vector, and then every other label is cheap to identify, so the dimension is small; but one binary answer per example reveals almost nothing about the vector, so a learner pays for every instance separately. In this family $\log K$ is of order $\log^2D$. A variant with $K$ polynomial in $D$ gives a lower bound of order $D^{2-1/r}/(\eps\log^2D)$ for every fixed odd $r\ge3$, with $K\le D^{4r}$. As a consequence, no function of $D$, $K$, $\eps$ and the failure probability that is non-decreasing in $D$ describes the sample complexity of all classes and query families up to polylogarithmic factors in $K$ and the inverse failure probability. The results concern specific classes in the realizable setting; for singleton queries and for balanced query families, bounds linear in $D$ are known.
\end{abstract}

\section{Introduction}

In multiclass PAC learning the learner usually sees the true label of every training example. Under \emph{query feedback}, the setting introduced in~\cite{src}, it sees less: a family $\Q$ of subsets of the label space $\Y$ is fixed, and for each example the learner chooses one set $Q\in\Q$ and is told only whether the true label belongs to $Q$. If $\Q$ consists of all singletons, this is multiclass learning with bandit feedback, whose sample complexity in the realizable case was determined up to logarithmic factors in~\cite{bandit}. For general $\Q$, the paper~\cite{src} introduces the \emph{query dimension} $\QD(\H)$ of a hypothesis class $\H$ (Definition~\ref{def:dim} below), a combinatorial parameter that measures how costly it is to separate the candidate labels at an instance with the available queries, and that equals the bandit parameter of~\cite{bandit} when the queries are singletons.

Let $m_\Q(\H;\eps,\delta)$ be the sample complexity for error $\eps$ and failure probability $\delta$, let $K=|\Y|$ and $D=\QD(\H)$. It is shown in~\cite{src} that, for $\H$ non-trivial (Definition~\ref{def:nontrivial}) and $0<\eps,\delta\le1/8$,
\begin{equation}\label{eq:known}
\Omega\Big(\frac{D+\log(1/\delta)}{\eps}\Big)\ \le\ m_\Q(\H;\eps,\delta)\ \le\ O\Big(\frac{D\log^3K}{\eps}\Big(D\log K+\log\frac1\delta\Big)\Big).
\end{equation}
The two sides differ by a factor of order $D$, up to logarithmic factors. For query families that can split every candidate set into two parts of comparable size (\emph{balanced} families), \cite{src} proves an upper bound linear in $D$ up to logarithmic factors, and for singleton queries a linear bound is known as well~\cite{bandit}. Whether a corresponding characterization holds for arbitrary query families is stated in~\cite{src} as the main open question.

\paragraph{Results.}
We show that for arbitrary query families the factor $D^2$ in the upper bound is necessary up to factors polylogarithmic in $K$.

\begin{theorem}\label{thm:main}
Let $d\ge2$ be an integer, let $q$ be a prime with $q\ge48\ln(100d)$, and let $k=2\lceil\log_8(120d)\rceil+2$. There are finite sets $\X,\Y$ with $|\X|=d+1$ and $K=|\Y|=q^{2k}$, a class $\H\subseteq\Y^\X$ and a family $\Q\subseteq2^\Y$ such that:
\begin{enumerate}
\item[(a)] $d\,k\log_2q\le \QD(\H)\le \max\{2k(q-1),\,d\lceil k\log_2q\rceil\}\le \max\{d,q\}\log_2K$;
\item[(b)] $\H$ is non-trivial under $\Q$;
\item[(c)] for all $0<\eps\le1/8$ and $0<\delta\le1/2$,
\[
m_\Q(\H;\eps,\delta)\ >\ \Big\lfloor\frac{dq}{128\,\eps}\Big\rfloor .
\]
\end{enumerate}
\end{theorem}

With $d=q$ this gives the lower bound announced in the abstract.

\begin{corollary}\label{cor:quad}
Let $q\ge523$ be a prime, and let $(\H,\Q)$ be as in Theorem~\ref{thm:main} with $d=q$. Put $D=\QD(\H)$ and $K=|\Y|$. Then $\tfrac12q\log_2K\le D\le q\log_2K$, $D=\Theta(q\log^2q)$, $\log K=\Theta(\log^2D)$, and for all $0<\eps\le1/8$ and $0<\delta\le1/2$,
\[
m_\Q(\H;\eps,\delta)\ >\ \frac{q^2}{128\,\eps}\ \ge\ \frac{D^2}{128\,\eps\,\log_2^2K}.
\]
Consequently, for no $c>0$ and $C>0$ does the bound
\[
m_\Q(\H;\eps,\delta)\ \le\ \frac{C\,D^{2-c}\,(\log_2K)^C(\log_2(2/\delta))^C}{\eps}
\]
hold for all finite non-trivial $(\H,\Q)$ and all $0<\eps,\delta\le1/8$.
\end{corollary}

In Corollary~\ref{cor:quad} the number of labels is $K=\exp(\Theta(\log^2D))$, which is quasi-polynomial in $D$. If $K$ is required to be polynomial in $D$, the construction still gives every exponent below $2$.

\begin{theorem}\label{thm:poly}
Let $r\ge3$ be an odd integer and $c_r=1/(1280r^2)$. For every sufficiently large prime $q$ (depending on $r$) there are a finite class $\H$ and a query family $\Q$, with $\H$ non-trivial under $\Q$, such that $D=\QD(\H)\ge q$, $K=q^{4r}\le D^{4r}$, and for all $0<\eps\le1/8$ and $0<\delta\le1/2$,
\[
m_\Q(\H;\eps,\delta)\ \ge\ c_r\,\frac{D^{2-1/r}}{\eps\,\log_2^2D}.
\]
\end{theorem}

Theorem~\ref{thm:main} also has a consequence for the question of a characterization. For singleton queries the sample complexity is linear in $D$, and for the classes of Corollary~\ref{cor:quad} it is quadratic, up to logarithmic factors. So the number $D$ alone cannot describe the sample complexity.

\begin{corollary}\label{cor:nochar}
Let $C>0$. There is no function $g(D,K,\eps,\delta)$, non-decreasing in $D$, such that, with $P=C(\log_2K)^C(\log_2(2/\delta))^C$,
\[
\frac{g(\QD(\H),K,\eps,\delta)}{P}\ \le\ m_\Q(\H;\eps,\delta)\ \le\ P\cdot g(\QD(\H),K,\eps,\delta)
\]
for all finite non-trivial $(\H,\Q)$ with $K$ labels and all $0<\eps,\delta\le1/8$.
\end{corollary}

Table~\ref{tab:bounds} summarizes the bounds.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Query family & Lower bound & Upper bound\\
\midrule
singletons & $D/\eps$ \,\cite{src,bandit} & $D/\eps$ \,\cite{bandit}\\
balanced & $D/\eps$ \,\cite{src} & $D/\eps$ \,\cite{src}\\
arbitrary, previous best bound & $D/\eps$ \,\cite{src} & $D^2/\eps$ \,\cite{src}\\
arbitrary, this paper & $D^2/\eps$ for suitable $(\H,\Q)$ & \\
\bottomrule
\end{tabular}
\caption{Sample complexity in terms of the query dimension $D$ for non-trivial classes and constant $\delta$, with factors polylogarithmic in $K$ suppressed.}
\label{tab:bounds}
\end{table}

\paragraph{Idea of the construction.}
The query dimension charges an instance $x_i$ for the cost of separating the labels that are possible at $x_i$ \emph{once the labels at all other instances of a witness are fixed}. We use this as follows. A hidden vector $\beta$ over a finite field $\F_q$ is shared by the labels at $d$ instances: all of them lie in the coset $\Y_\beta=\{y:F(y)=\beta\}$ of a linear code. One complete label determines $\beta$, and for each $\beta$ the query family contains about $\log_2|\Y_\beta|$ ``bit'' queries that identify a label inside $\Y_\beta$. Hence every witness with at least two of the $d$ instances is cheap. The learner, however, does not know $\beta$, there are too many cosets to guess the right one, and the only other queries are ``needle'' queries that ask whether one coordinate of the label has one particular value. A needle query succeeds with probability about $1/q$. With fewer than $q/8$ examples at an instance the learner finds, except with small probability, at most half of the $k$ coordinates that would be needed to say anything about $\beta$. It therefore needs an order of $q$ examples at each of the $d$ instances.

\paragraph{Scope and limits.}
The lower bounds hold for the specific classes constructed here and not for every class of dimension $D$. In Corollary~\ref{cor:quad} we need $q\ge523$, and $K$ is quasi-polynomial in $D$; for $K$ polynomial in $D$ we obtain the exponent $2-1/r$, with $K\le D^{4r}$, and not the exponent $2$. The setting is realizable, and nothing is claimed for the agnostic setting. The query families constructed here are neither singleton families nor balanced with a constant independent of $q$, since every query contains at most a $1/q$ fraction of all labels; for those two cases linear bounds are known~\cite{src,bandit}. Corollary~\ref{cor:nochar} concerns the parameter $\QD$; it does not exclude that another parameter characterizes the sample complexity for arbitrary query families. To our knowledge, no lower bound superlinear in $D$ was known before for this problem.

\section{Preliminaries}

\paragraph{Model~\cite{src}.}
Let $\X$ be a set of instances, $\Y$ a finite set of $K\ge2$ labels, $\H\subseteq\Y^\X$ a nonempty hypothesis class and $\Q\subseteq2^\Y$ a family of queries. A target $h^*\in\H$ and a distribution $\DD$ on $\X$ are unknown to the learner. In round $t=1,\dots,m$ the learner observes an instance $x_t$ drawn independently from $\DD$, chooses a query $Q_t\in\Q$, which may depend on $x_t$, on the preceding instances, queries and answers, and on internal randomness, and receives the answer $b_t=\ind\{h^*(x_t)\in Q_t\}$. After $m$ rounds it returns a classifier $\hat h:\X\to\Y$, which need not belong to $\H$. Its error is $\Pr_{x\sim\DD}[\hat h(x)\ne h^*(x)]$. For $\eps,\delta\in(0,1)$ the sample complexity $m_\Q(\H;\eps,\delta)$ is the least $m$ for which some learner has, for every $\DD$ and every $h^*\in\H$, error more than $\eps$ with probability at most $\delta$. A learner may ignore rounds, so if every learner with $m$ rounds fails this requirement, then $m_\Q(\H;\eps,\delta)>m$. The sample complexity is non-increasing in $\delta$.

\paragraph{Query dimension~\cite{src}.}
A \emph{$\Q$-decision tree} $T$ is a finite rooted binary tree whose internal nodes are labelled by queries from $\Q$; at a node labelled $A$ a label $y$ follows the edge $\ind\{y\in A\}$. Its depth is the maximum number of internal nodes on a path from the root to a leaf. For a nonempty set $C\subseteq\Y$ let $\Pi_T(C)$ be the partition of $C$ into the nonempty sets of labels that reach the same leaf. The tree \emph{completely refines} $C$ if all cells are singletons. Put $\rho_\Q(C)=0$ if $|C|=1$, and for $|C|\ge2$ let
\[
\rho_\Q(C)=\inf_{T:\,|\Pi_T(C)|\ge2}\ \mathrm{depth}(T)\,\frac{|C|-1}{|\Pi_T(C)|-1},
\]
with value $\infty$ if there is no such tree. If a tree of depth $t$ completely refines $C$, then $\rho_\Q(C)\le t$.

\begin{definition}[\cite{src}]\label{def:dim}
A \emph{witness} consists of distinct instances $x_1,\dots,x_n$ and a nonempty finite set $W\subseteq\{(h(x_1),\dots,h(x_n)):h\in\H\}$. For $w\in W$ the \emph{$i$-line} through $w$ is $L_i^W(w)=\{u_i:u\in W,\ u_j=w_j\text{ for all }j\ne i\}$. With $r_i(W)=\min_{w\in W}\rho_\Q(L_i^W(w))$, the cost of the witness is $\sum_{i=1}^nr_i(W)$, and $\QD(\H)$ is the supremum of the costs of all witnesses.
\end{definition}

\begin{definition}[\cite{src}]\label{def:nontrivial}
$\H$ is \emph{non-trivial under $\Q$} if $\QD(\H)$ is finite and is attained by a witness on at least two instances.
\end{definition}

We use two facts on $\rho_\Q$, both from~\cite{src}, and include the short proofs.

\begin{lemma}\label{lem:rho}
Let $C\subseteq\Y$ with $|C|\ge2$.
\begin{enumerate}
\item[(i)] $\rho_\Q(C)\ge\log_2|C|$.
\item[(ii)] If $\Q$ is the family of all singletons, then $\rho_\Q(C)=|C|-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $T$ have depth $t$ and $p\ge2$ cells on $C$. Then $p\le2^t$ and $p\le|C|$. The function $p\mapsto(\log_2p)/(p-1)$ is decreasing for $p\ge2$, so $t\,(|C|-1)/(p-1)\ge(|C|-1)(\log_2p)/(p-1)\ge\log_2|C|$.

(ii) Let $T$ have depth $t$ and only singleton queries. A label that leaves the path of answers $0$ at a node with query $\{y\}$ is $y$ itself. So the cells are at most $t$ singletons and at most one further cell, $p\le t+1$, and $t(|C|-1)/(p-1)\ge|C|-1$ if $p\ge2$. A tree with the single query $\{y\}$, $y\in C$, has $t=1$ and $p=2$ and attains this value.
\end{proof}

\paragraph{Two standard inequalities.}
If $V$ is a sum of independent indicator variables and $\E V\le\mu$, then Chernoff's bound gives $\Pr[V\ge2\mu]\le e^{-\mu/3}$, and if $\E V\ge\mu$, then $\Pr[V\le\mu/2]\le e^{-\mu/8}$. For events $A_1,\dots,A_n$ let $S_a$ be the sum of $\Pr[A_{j_1}\cap\dots\cap A_{j_a}]$ over all $j_1<\dots<j_a$, with $S_0=1$. Bonferroni's inequalities state that
\[
\Pr\big[\text{no }A_j\text{ occurs}\big]\ \ge\ \sum_{a=0}^{u}(-1)^aS_a\ \ (u\text{ odd}),\qquad
\Pr\big[\text{no }A_j\text{ occurs}\big]\ \le\ \sum_{a=0}^{u}(-1)^aS_a\ \ (u\text{ even}).
\]

\section{The construction}\label{sec:constr}

Let $d\ge2$, let $k\ge2$ be even, and let $q\ge2k$ be a prime.

\paragraph{Labels.}
Let $\Y=\F_q^{2k}$, so $K=q^{2k}$ and $\log_2K=2k\log_2q$. Choose distinct $a_1,\dots,a_{2k}\in\F_q$, which is possible since $q\ge2k$, and let $F:\Y\to\F_q^k$ be the linear map with the $k\times2k$ Vandermonde matrix $(a_j^{\,i-1})_{1\le i\le k,\,1\le j\le2k}$. For $\beta\in\F_q^k$ let
\[
\Y_\beta=\{y\in\Y:F(y)=\beta\}.
\]

\paragraph{Instances and hypotheses.}
Let $\X=\{x_0,x_1,\dots,x_d\}$. The class $\H$ consists of all $h:\X\to\Y$ with $h(x_0)=0$ for which there is \emph{one} $\beta\in\F_q^k$ with $h(x_i)\in\Y_\beta$ for all $i=1,\dots,d$.

\paragraph{Queries.}
The family $\Q$ consists of two kinds of sets.
\begin{itemize}
\item \emph{Needle queries} $N_{j,c}=\{y\in\Y:y_j=c\}$ for $1\le j\le2k$ and $c\in\F_q$.
\item \emph{Bit queries} $B_{\beta,l}$ for $\beta\in\F_q^k$ and $1\le l\le\lceil k\log_2q\rceil$: number the elements of $\Y_\beta$ by $0,1,\dots,|\Y_\beta|-1$, and let $B_{\beta,l}$ be the set of all $y\in\Y_\beta$ whose number has $l$-th binary digit $1$.
\end{itemize}

\begin{lemma}\label{lem:coset}
Let $\beta\in\F_q^k$ and let $S\subseteq\{1,\dots,2k\}$ with $|S|=k$. The map $y\mapsto(y_j)_{j\in S}$ is a bijection from $\Y_\beta$ to $\F_q^S$. In particular $|\Y_\beta|=q^k$, and if $y$ is uniform on $\Y_\beta$, then any at most $k$ coordinates of $y$ are independent and uniform on $\F_q$.
\end{lemma}

\begin{proof}
The $k$ columns of the matrix with index outside $S$ form a square Vandermonde matrix with distinct nodes, which is invertible. So for all values $(y_j)_{j\in S}$ there is exactly one choice of the other $k$ coordinates with $F(y)=\beta$.
\end{proof}

Since $|\Y_\beta|=q^k\le2^{\lceil k\log_2q\rceil}$, the bit queries $B_{\beta,1},B_{\beta,2},\dots$ determine the number of a label in $\Y_\beta$. Each $B_{\beta,l}$ is nonempty, because $q^k>2^{\lceil k\log_2q\rceil-1}$. Bit queries for different $\beta$ are therefore different sets, and no bit query is a needle query, since $|B_{\beta,l}|\le q^k<q^{2k-1}=|N_{j,c}|$.

\section{The query dimension of the construction}

\begin{proposition}\label{prop:dim}
For $\H$ and $\Q$ of Section~\ref{sec:constr},
\[
d\,k\log_2q\ \le\ \QD(\H)\ \le\ \max\{2k(q-1),\ d\lceil k\log_2q\rceil\}\ \le\ \max\{d,q\}\log_2K,
\]
and $\H$ is non-trivial under $\Q$.
\end{proposition}

\begin{proof}
\emph{Upper bound.} Let $W$ be a witness. If $x_0$ is one of its instances, all lines at $x_0$ are $\{0\}$, and $x_0$ contributes $0$.

Suppose that exactly one instance $x_i$ with $i\ge1$ occurs. For each coordinate $j$, asking $N_{j,c}$ for $q-1$ of the values $c\in\F_q$ determines $y_j$. So a tree of depth $2k(q-1)$ completely refines every subset of $\Y$, and the cost of $W$ is at most $2k(q-1)$.

Suppose that at least two instances $x_i,x_{i'}$ with $i,i'\ge1$ occur. On a line at $x_i$ the label at $x_{i'}$ is fixed, say to $y'$. Every hypothesis that realizes a vector of this line has $h(x_i)\in\Y_\beta$ with $\beta=F(y')$, so the line is a subset of $\Y_\beta$. The queries $B_{\beta,l}$, $1\le l\le\lceil k\log_2q\rceil$, completely refine it. So each of the at most $d$ instances other than $x_0$ contributes at most $\lceil k\log_2q\rceil$.

For the last inequality note that $\log_2K=2k\log_2q\ge2k$, and that $\lceil k\log_2q\rceil\le2k\log_2q$ since $k\log_2q\ge1$.

\emph{Lower bound.} Fix $\beta$. The set $W=(\Y_\beta)^d$ on the instances $x_1,\dots,x_d$ is a witness, and all its lines are equal to $\Y_\beta$. By Lemma~\ref{lem:rho}(i) its cost is at least $d\log_2|\Y_\beta|=d\,k\log_2q$.

\emph{Non-triviality.} There are finitely many witnesses, since $\X$ and $\Y$ are finite, and all costs are finite by the first part. So $\QD(\H)$ is attained by some witness $W$, and $\QD(\H)>0$ by the second part. If $W$ has only one instance, this instance is some $x_i$ with $i\ge1$. Then $\{(w,0):w\in W\}$ is a witness on the two instances $x_i,x_0$ with the same cost.
\end{proof}

\section{Few examples do not suffice}

This section contains the main step, with general parameters. Let $d,k,q$ and $(\H,\Q)$ be as in Section~\ref{sec:constr}. Let $0<\eps\le1/8$ and let $\DD$ be the distribution on $\X$ with
\[
\DD(x_0)=1-8\eps,\qquad\DD(x_i)=\frac{8\eps}{d}\quad(1\le i\le d).
\]
The target is random: $\beta$ is uniform on $\F_q^k$, and given $\beta$ the labels $y_i=h^*(x_i)$, $1\le i\le d$, are independent and uniform on $\Y_\beta$. Together with $h^*(x_0)=0$ this always defines an element of $\H$.

\begin{proposition}\label{prop:lower}
Let $0<v\le1/8$, let $u$ be an odd integer with $1\le u\le k/2$, and let $m=\lfloor dqv/(16\eps)\rfloor$. For every learner with $m$ rounds, the probability, over the target, the sample and the internal randomness, that $\hat h(x_i)\ne h^*(x_i)$ for \emph{all} $i=1,\dots,d$ is at least $1-\eta$, where
\[
\eta\ =\ d\,e^{-qv/6}\ +\ \frac{d}{(k/2+1)!}\Big(\frac{8v}{7}\Big)^{k/2+1}\ +\ d\,v\,q^{1-k}\ +\ \frac{8}{7}\cdot\frac{d\,v^u}{u!}\ +\ \frac{8}{7}\,d\,q^{-k/2}.
\]
\end{proposition}

The five terms correspond to: an instance with too many examples, an instance with too many successful needle queries, a bit query for the right $\beta$, the information on $\beta$ contained in the answers, and a lucky guess of a label. We prove the proposition in several steps.

\paragraph{Conditioning.}
It suffices to prove the bound for each fixed value of the internal randomness, so we assume that the learner is deterministic. For $i\ge1$ let $V_i$ be the number of rounds $t$ with $x_t=x_i$. Then $\E V_i=8\eps m/d\le qv/2$, and by Chernoff's bound and a union bound
\begin{equation}\label{eq:visits}
\Pr\big[V_i\ge qv\text{ for some }i\ge1\big]\ \le\ d\,e^{-qv/6}.
\end{equation}
The instance sequence is independent of the target. From now on we fix an instance sequence with $V_i\le qv$ for all $i\ge1$. The queries and the output of the learner are then functions of the sequence of answers, which we call the \emph{transcript} $\tau=(b_1,\dots,b_m)\in\{0,1\}^m$. Let $\Pr_\beta$ denote the law of the transcript and the labels, given $\beta$.

\paragraph{The reference process.}
Let $\Pr_0$ be the law of the transcript when the same learner interacts with the following answers: the labels $y_1,\dots,y_d$ are independent and uniform on all of $\Y$; needle queries are answered truthfully; every bit query asked at an instance $x_i$ with $i\ge1$ is answered $0$; and queries at $x_0$ are answered truthfully with the label $0$. This process does not correspond to a target in $\H$ and is used only for comparison. Its transcript law does not depend on $\beta$.

For a transcript $\tau$ and $i\ge1$ let $R_i(\tau)$ be the set of all $y\in\Y$ that agree with the answers in $\tau$ to all needle queries asked at $x_i$. A coordinate $j$ is \emph{hit} at $x_i$ if some query $N_{j,c}$ at $x_i$ is answered $1$. Let $J_i(\tau)$ be the set of coordinates hit at $x_i$. We call $\tau$ \emph{good for $\beta$} if $\Pr_0(\tau)>0$ and
\begin{enumerate}
\item[(G1)] $|J_i(\tau)|\le k/2$ for all $i\ge1$;
\item[(G2)] no query $B_{\beta,l}$ is asked at an instance $x_i$ with $i\ge1$.
\end{enumerate}

\begin{lemma}\label{lem:ref}
If $\beta$ is uniform on $\F_q^k$ and independent of the reference process, the probability that the transcript of the reference process is not good for $\beta$ is at most
\[
\frac{d}{(k/2+1)!}\Big(\frac{8v}{7}\Big)^{k/2+1}+d\,v\,q^{1-k}.
\]
\end{lemma}

\begin{proof}
(G1) In the reference process, given the history before a round, the labels $y_1,\dots,y_d$ are independent, and $y_i$ is uniform on the set of labels that agree with the needle answers at $x_i$ so far, since bit answers and answers at $x_0$ carry no information on the labels. This set is a product: a hit coordinate is fixed, and a coordinate $j$ that is not hit is uniform on $\F_q$ without the values $c$ for which $N_{j,c}$ was answered $0$. There are at most $V_i-1\le qv$ such values. So a query at $x_i$ hits a new coordinate with conditional probability at most
\[
\frac1{q-qv}\ \le\ \frac{8}{7q}.
\]
Let $s=k/2+1$. If at least $s$ coordinates are hit at $x_i$, there are $s$ rounds at $x_i$ each of which hits a new coordinate. For $s$ given rounds this has probability at most $(8/(7q))^s$, by conditioning successively. A union bound over at most $\binom{V_i}{s}\le(qv)^s/s!$ choices of the rounds gives at most $(8v/7)^s/s!$. We sum over the $d$ instances.

(G2) At most $\sum_{i\ge1}V_i\le dqv$ queries are asked at $x_1,\dots,x_d$, so bit queries for at most $dqv$ different vectors are asked there. Since $\beta$ is independent of the transcript and uniform on $q^k$ vectors, it is among them with probability at most $dqv/q^k$.
\end{proof}

\begin{lemma}\label{lem:lik}
If $\tau$ is good for $\beta$, then
\[
\Pr_\beta(\tau)\ \ge\ \Big(1-\frac87\cdot\frac{v^u}{u!}\Big)^d\,\Pr_0(\tau).
\]
\end{lemma}

\begin{proof}
Since the learner is deterministic and the instance sequence is fixed, a process produces the transcript $\tau$ if and only if its labels give the answers of $\tau$ to the queries that belong to $\tau$. Because $\Pr_0(\tau)>0$, the answers at $x_0$ are the true ones for the label $0$, and all bit queries at $x_1,\dots,x_d$ have the answer $0$ in $\tau$. Hence
\[
\Pr_0(\tau)=\prod_{i=1}^d\frac{|R_i(\tau)|}{|\Y|}.
\]
Under $\Pr_\beta$ the labels lie in $\Y_\beta$. A bit query $B_{\beta',l}$ with $\beta'\ne\beta$ has the true answer $0$, and by (G2) no bit query with $\beta'=\beta$ is asked at $x_1,\dots,x_d$. Hence
\[
\Pr_\beta(\tau)=\prod_{i=1}^d\frac{|R_i(\tau)\cap\Y_\beta|}{|\Y_\beta|}.
\]
We compare the factors for one $i$. Let $J=J_i(\tau)$ and $s=|J|\le k/2$. For $j\notin J$ let $E_j$ be the set of values $c$ for which $N_{j,c}$ is asked at $x_i$ (with answer $0$), and let $p_j=|E_j|/q$. Then
\begin{equation}\label{eq:sump}
\sum_{j\notin J}p_j\ \le\ \frac{V_i}{q}\ \le\ v\ \le\ \frac18 .
\end{equation}
Since $R_i(\tau)$ is nonempty, a label $y$ is in $R_i(\tau)$ if and only if $y_j$ is the hit value for $j\in J$ and $y_j\notin E_j$ for $j\notin J$. Let $\pi=\prod_{j\notin J}(1-p_j)$. For $y$ uniform on $\Y$ we get
\[
\frac{|R_i(\tau)|}{|\Y|}=q^{-s}\,\pi,\qquad \pi\ \ge\ 1-\sum_{j\notin J}p_j\ \ge\ \frac78 .
\]
Now let $y$ be uniform on $\Y_\beta$. By Lemma~\ref{lem:coset} the hit values occur at the coordinates in $J$ with probability $q^{-s}$, and given this, any at most $k-s$ further coordinates are independent and uniform. Let $\pi_\beta$ be the conditional probability that $y_j\notin E_j$ for all $j\notin J$, so that
\[
\frac{|R_i(\tau)\cap\Y_\beta|}{|\Y_\beta|}=q^{-s}\,\pi_\beta .
\]
Let $e_a$ be the $a$-th elementary symmetric polynomial of the numbers $p_j$, $j\notin J$. For $a\le k-s$ the sum $S_a$ of the events $\{y_j\in E_j\}$ is equal to $e_a$, both for $y$ uniform on $\Y$ and for $y$ uniform on $\Y_\beta$ under the condition on $J$. Since $u\le k/2\le k-s$ and $u$ is odd, Bonferroni's inequalities give
\[
\pi_\beta\ \ge\ \sum_{a=0}^{u}(-1)^ae_a\ =\ \sum_{a=0}^{u-1}(-1)^ae_a\ -\ e_u\ \ge\ \pi-e_u .
\]
By~\eqref{eq:sump}, $e_u\le(\sum_jp_j)^u/u!\le v^u/u!$. With $\pi\ge7/8$ we obtain $\pi_\beta/\pi\ge1-\frac87v^u/u!$. This number is positive because $v\le1/8$. Multiplying over $i=1,\dots,d$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:guess}
Let $\tau$ be good for $\beta$. Given $\beta$ and the transcript $\tau$, the probability that $\hat h(x_i)=y_i$ for some $i\ge1$ is at most $\frac87\,d\,q^{-k/2}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:lik}, $\Pr_\beta(\tau)>0$. Given $\beta$ and $\tau$, the labels are independent and $y_i$ is uniform on $R_i(\tau)\cap\Y_\beta$, while $\hat h$ is determined by $\tau$. In the notation of the proof of Lemma~\ref{lem:lik}, each single coordinate $y_j$ with $j\notin J$ is uniform given the hit values, because $s+1\le k/2+1\le k$. A union bound and~\eqref{eq:sump} give $\pi_\beta\ge1-\sum_{j\notin J}p_j\ge7/8$, so
\[
|R_i(\tau)\cap\Y_\beta|\ =\ q^{k-s}\,\pi_\beta\ \ge\ \tfrac78\,q^{k/2}.
\]
Hence $\hat h(x_i)=y_i$ has conditional probability at most $\frac87q^{-k/2}$. We sum over $i$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Fix the internal randomness and an instance sequence with $V_i\le qv$ for all $i\ge1$. By Lemma~\ref{lem:lik} and Bernoulli's inequality, whose use is allowed since $\frac87v^u/u!\le1$,
\[
\Pr_\beta[\tau\text{ good for }\beta]\ \ge\ \Big(1-\frac87\cdot\frac{d\,v^u}{u!}\Big)\,\Pr_0[\tau\text{ good for }\beta]\ \ge\ \Pr_0[\tau\text{ good for }\beta]-\frac87\cdot\frac{d\,v^u}{u!}.
\]
We average over $\beta$ and use Lemma~\ref{lem:ref}. In the true process the transcript is good for $\beta$ with probability at least
\[
1-\frac{d}{(k/2+1)!}\Big(\frac{8v}{7}\Big)^{k/2+1}-d\,v\,q^{1-k}-\frac87\cdot\frac{d\,v^u}{u!}.
\]
By Lemma~\ref{lem:guess}, the probability that the transcript is good and $\hat h(x_i)=h^*(x_i)$ for some $i\ge1$ is at most $\frac87dq^{-k/2}$. Finally, by~\eqref{eq:visits}, the instance sequence violates the assumption with probability at most $d\,e^{-qv/6}$.
\end{proof}

\begin{corollary}\label{cor:transfer}
In the situation of Proposition~\ref{prop:lower}, if $\eta<1/2$, then $m_\Q(\H;\eps,\delta)>\lfloor dqv/(16\eps)\rfloor$ for all $0<\delta\le1/2$.
\end{corollary}

\begin{proof}
If $\hat h$ is wrong at all of $x_1,\dots,x_d$, its error is at least $8\eps>\eps$. For every learner with $m=\lfloor dqv/(16\eps)\rfloor$ rounds this has probability at least $1-\eta>1/2$ on average over the random target. So for some fixed target $h^*\in\H$ the error is more than $\eps$ with probability more than $1/2\ge\delta$.
\end{proof}

\section{Proofs of the theorems}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $a=\lceil\log_8(120d)\rceil$, so $k=2a+2$. Since $d\ge2$, we have $\log_8(120d)\ge\log_8240>2$ and $a\ge3$, $k\ge8$.

\emph{The condition $q\ge2k$.} We have $2k=4a+4\le4\log_8(120d)+8\le2\ln(120d)+8\le2\ln(100d)+9$, using $4/\ln8<2$ and $2\ln1.2<1$. Since $\ln(100d)\ge\ln200>5$, this is less than $48\ln(100d)\le q$. So the construction of Section~\ref{sec:constr} is defined, and $q\ge48\cdot5=240$. Parts (a) and (b) are Proposition~\ref{prop:dim}.

\emph{Part (c).} We use Proposition~\ref{prop:lower} with $v=1/8$, for which $dqv/(16\eps)=dq/(128\eps)$. Let $u$ be the largest odd integer with $u\le k/2=a+1$. Then $u\ge a\ge3$. We bound the five terms of $\eta$.
\begin{enumerate}
\item[(1)] $d\,e^{-q/48}\le d/(100d)=0.01$.
\item[(2)] With $s=k/2+1=a+2\ge5$, we have $(8v/7)^s/s!=7^{-s}/s!\le8^{-s}$, because $(8/7)^s\le s!$. Since $8^{-s}\le8^{-2}/(120d)=1/(7680d)$, the second term is at most $1/7680$.
\item[(3)] We have $q^k=q^2q^{2a}\ge q^2\,8^{2a}\ge q^2(120d)^2$. So the third term is $dq/(8q^k)\le1/(8\cdot14400\,dq)<10^{-6}$.
\item[(4)] $v^u/u!\le8^{-a}/3!\le1/(720d)$, so the fourth term is at most $\frac87\cdot\frac1{720}=\frac1{630}$.
\item[(5)] $q^{k/2}=q\cdot q^a\ge q\cdot8^a\ge120\,dq$, so the fifth term is at most $\frac87\cdot\frac1{120q}=\frac1{105q}<10^{-4}$.
\end{enumerate}
Together, $\eta<0.01+0.0002+0.000001+0.0016+0.0001<0.02$. Corollary~\ref{cor:transfer} gives part (c).
\end{proof}

\begin{remark}
The proof shows more than stated: with $\lfloor dq/(128\eps)\rfloor$ rounds, every learner has, for some target, error at least $8\eps$ with probability more than $0.98$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
We use the construction of Section~\ref{sec:constr} with $k=2r$ and $d=q$, where $q\ge4r=2k$. By Proposition~\ref{prop:dim}, $\H$ is non-trivial and
\[
q\ \le\ q\cdot2r\log_2q\ \le\ D\ \le\ q\log_2K=4r\,q\log_2q ,
\]
and $K=q^{4r}\le D^{4r}$. We use Proposition~\ref{prop:lower} with
\[
v=(100q)^{-1/r},\qquad u=r=k/2 ,
\]
where $u$ is odd by assumption, and $v\le1/8$ for $q$ large. As $q\to\infty$ with $r$ fixed, the five terms of $\eta$ behave as follows.
\begin{enumerate}
\item[(1)] $qv=100^{-1/r}q^{1-1/r}$, so $q\,e^{-qv/6}\to0$.
\item[(2)] $q\,v^{r+1}=q\,(100q)^{-1-1/r}\to0$, so the second term tends to $0$.
\item[(3)] $q\,v\,q^{1-2r}\to0$.
\item[(4)] $\frac87\cdot\frac{q\,v^r}{r!}=\frac{8}{700\,r!}\le\frac1{525}$.
\item[(5)] $\frac87\,q^{1-r}\to0$.
\end{enumerate}
So $\eta<1/2$ for all sufficiently large $q$, and Corollary~\ref{cor:transfer} gives, for all $0<\eps\le1/8$ and $0<\delta\le1/2$,
\[
m_\Q(\H;\eps,\delta)\ \ge\ \frac{q^2v}{16\,\eps}\ =\ \frac{q^{2-1/r}}{16\cdot100^{1/r}\,\eps}\ \ge\ \frac{q^{2-1/r}}{80\,\eps},
\]
since $100^{1/r}\le100^{1/3}<5$. From $D\le4rq\log_2q\le4rq\log_2D$ we get $q\ge D/(4r\log_2D)$, and since $4r\log_2D\ge1$,
\[
q^{2-1/r}\ \ge\ \frac{D^{2-1/r}}{(4r\log_2D)^{2-1/r}}\ \ge\ \frac{D^{2-1/r}}{16\,r^2\log_2^2D}.
\]
This proves the theorem with $c_r=1/(80\cdot16\,r^2)=1/(1280r^2)$.
\end{proof}

\section{Proofs of the corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:quad}]
The function $q-48\ln(100q)$ is increasing for $q>48$, and it is positive at $q=523$, where $48\ln52300<522$. So Theorem~\ref{thm:main} applies with $d=q$ for every prime $q\ge523$. Part (a) gives $D\le q\log_2K$ and $D\ge q\,k\log_2q=\frac12q\log_2K$. Since $k=2\lceil\log_8(120q)\rceil+2=\Theta(\log q)$, we have $\log_2K=2k\log_2q=\Theta(\log^2q)$, $D=\Theta(q\log^2q)$, $\log D=\Theta(\log q)$ and $\log K=\Theta(\log^2D)$. Part (c) states that the integer $m_\Q(\H;\eps,\delta)$ is larger than $\lfloor q^2/(128\eps)\rfloor$. Hence it is larger than $q^2/(128\eps)$, and $q\ge D/\log_2K$ gives the second inequality.

For the last statement take $\eps=\delta=1/8$. The assumed bound would give
\[
\frac{D^2}{\log_2^2K}\ \le\ 128\,C\,4^C\,D^{2-c}(\log_2K)^C ,
\]
so $D^c\le128\,C\,4^C(\log_2K)^{C+2}$. Along the classes above, $D\to\infty$ and $\log K=\Theta(\log^2D)$, which is a contradiction for large $D$.
\end{proof}

Theorem~\ref{thm:poly} gives the same conclusion when the number of labels is polynomially bounded: for every $c>0$ take an odd $r>1/c$ with $r\ge3$; then no bound of the form $C\,D^{2-c}(\log_2K)^C(\log_2(2/\delta))^C/\eps$ holds for all finite non-trivial classes with $K\le D^{4r}$.

For Corollary~\ref{cor:nochar} we need a class with singleton queries and small sample complexity.

\begin{lemma}\label{lem:single}
Let $n\ge1$ and $K\ge n+1$ be integers. There are a set $\Y'$ with $K$ labels, a class $\H'$ on two instances, and the family $\Q'$ of all singletons of $\Y'$, such that $\H'$ is non-trivial under $\Q'$, $\mathsf{D}_{\Q'}(\H')=n$, and for all $\eps,\delta\in(0,1)$
\[
m_{\Q'}(\H';\eps,\delta)\ \le\ \Big\lceil\frac{2n+8\ln(1/\delta)}{\eps}\Big\rceil .
\]
\end{lemma}

\begin{proof}
Let $|\Y'|=K$, fix $y_0\in\Y'$ and a set $S\subseteq\Y'$ with $|S|=n+1$. Let $\H'$ be the set of all $h:\{x_0,x_1\}\to\Y'$ with $h(x_0)=y_0$ and $h(x_1)\in S$. In every witness, $x_0$ contributes $0$, and the lines at $x_1$ are subsets of $S$, so by Lemma~\ref{lem:rho}(ii) the cost is at most $n$. The witness $\{y_0\}\times S$ on $x_0,x_1$ has cost $n$. So $\mathsf{D}_{\Q'}(\H')=n$, and $\H'$ is non-trivial.

The learner asks at the examples with instance $x_1$ the singletons of $n$ of the labels in $S$, one after the other. After $n$ such examples it knows $h^*(x_1)$: either one answer was $1$, or $h^*(x_1)$ is the remaining label. It returns $y_0$ at $x_0$ and the label found at $x_1$, or an arbitrary label if fewer than $n$ examples with instance $x_1$ occurred. Let $p=\DD(x_1)$. If $p\le\eps$, the error is at most $\eps$. If $p>\eps$ and $m$ is the number in the statement, the number $V$ of examples at $x_1$ has mean $mp\ge\mu:=2n+8\ln(1/\delta)$, and since $n\le\mu/2$, Chernoff's bound gives $\Pr[V<n]\le\Pr[V\le\mu/2]\le e^{-\mu/8}\le\delta$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:nochar}]
Suppose that such a function $g$ exists. Let $\eps=\delta=1/8$. Let $(\H,\Q)$ be the class of Corollary~\ref{cor:quad} for a prime $q\ge523$, with $D=\QD(\H)$ and $K=q^{2k}$ labels, and let $n=\lceil D\rceil$. By Proposition~\ref{prop:dim}, $D\le q\cdot2k\log_2q\le q^3$, because $2k\le q$ and $\log_2q\le q$. So $n+1\le K$, and Lemma~\ref{lem:single} gives a class $\H'$ with the same number $K$ of labels and $\mathsf{D}_{\Q'}(\H')=n\ge D$. With $P=C(\log_2K)^C4^C$, the assumption and the monotonicity of $g$ give
\[
m_{\Q'}(\H';\eps,\delta)\ \ge\ \frac{g(n,K,\eps,\delta)}{P}\ \ge\ \frac{g(D,K,\eps,\delta)}{P}\ \ge\ \frac{m_\Q(\H;\eps,\delta)}{P^2}\ \ge\ \frac{D^2}{128\,\eps\,P^2\log_2^2K}.
\]
On the other hand, by Lemma~\ref{lem:single}, $n\le D+1$ and $8\ln8<17$,
\[
m_{\Q'}(\H';\eps,\delta)\ \le\ \frac{2(D+1)+17}{\eps}+1\ \le\ \frac{2D+20}{\eps}.
\]
Hence $D^2\le128\,(2D+20)\,P^2\log_2^2K$. Since $\log K=\Theta(\log^2D)$, the right-hand side is at most $D$ times a power of $\log D$ for large $D$, up to a constant factor. This is a contradiction as $q\to\infty$.
\end{proof}

\section{Discussion}

\paragraph{Size of the parameters.}
For constant $\delta$ the bounds of Corollary~\ref{cor:quad} and of~\eqref{eq:known} together give, on the classes constructed here,
\[
\frac{D^2}{128\,\eps\,\log_2^2K}\ <\ m_\Q(\H;\eps,\delta)\ \le\ O\Big(\frac{D^2\log^4K}{\eps}\Big),
\]
where $\log K=\Theta(\log^2D)$. The linear lower bound of~\cite{src} has the explicit form $D/(128\eps)$ for $\delta\le1/8$. The bound $D^2/(128\eps\log_2^2K)$ is larger than this if $D>\log_2^2K$. This holds for every prime $q\ge523$: since $D\ge\frac12q\log_2K$, it suffices that $q>2\log_2K=4k\log_2q$. For $523\le q\le2184$ we have $120q<8^6$, so $k\le14$, and $56\log_2q<q$ holds at $q=523$ and hence for all larger $q$, as $q/\log_2q$ is increasing. For $q>2184$ we have $\log_2q>11$ and $k\le\frac23\log_2(120q)+4\le\frac23\log_2q+8.7$, so $4k\log_2q\le(\frac83+\frac{34.8}{11})\log_2^2q<6\log_2^2q<q$, as $q/\log_2^2q$ is increasing in this range and larger than $17$ at $q=2184$.

\paragraph{The lower bound on these classes.}
For the classes of Section~\ref{sec:constr} the bound of order $dq/\eps$ is close to the truth. A learner that treats the instances separately and identifies each label $h^*(x_i)$ with $n=2k(q-1)$ needle queries succeeds with $\lceil(d/\eps)(2n+8\ln(d/\delta))\rceil$ examples: the instances $x_i$ with $\DD(x_i)\le\eps/d$ have total mass at most $\eps$, and by Chernoff's bound and a union bound every other $x_i$ occurs at least $n$ times, except with probability at most $\delta$. For $d=q$ and constant $\delta$ this is $O(kq^2/\eps)$, which is larger than the lower bound $q^2/(128\eps)$ by a factor $O(k)=O(\log q)$ only.

\paragraph{Why the dimension is small.}
In a line of a witness all labels at the other instances are fixed. In the construction this fixes the hidden vector $\beta$, and the bit queries for this $\beta$ become useful. A learner obtains only one binary answer per example and does not reach this situation within the number of examples considered. This is the source of the gap between $D$ and $D^2$. For balanced families and for singleton queries the bounds of~\cite{src,bandit} show that such a gap does not occur, up to logarithmic factors.

\paragraph{Limits.}
We did not optimize the constants or the powers of $\log K$. For $K$ polynomial in $D$ the exponent of $D$ in Theorem~\ref{thm:poly} approaches $2$ only as the degree $4r$ of the polynomial grows, and we do not know whether the exponent $2$ is attained for a fixed degree. The agnostic setting is not treated. It also remains open which parameter characterizes the sample complexity for arbitrary query families; by Corollary~\ref{cor:nochar} such a parameter has to differ from $\QD$.

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{src} C.~Hutton, A.~Melrod, H.~Shao. PAC learning with query feedback. arXiv:2610.24332 (2026).
\bibitem{bandit} S.~Hanneke, Q.~Meng, S.~Moran, A.~Shaeiri. PAC learning with bandit feedback: Sharp sample complexity in the realizable setting. arXiv:2605.25678 (2026).
\end{thebibliography}
\end{document}